\documentclass[11pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \IfFileExists{glyphtounicode-cmr.tex}{\input{glyphtounicode-cmr.tex}}{}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage[hmargin=26mm,vmargin=22mm]{geometry}
\usepackage{microtype}
\usepackage{array,booktabs}
\usepackage{xcolor}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Linckelmann's conjecture on outer derivations of blocks},
  pdfauthor={},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainthm}{Theorem A}
\title[Linckelmann's conjecture on outer derivations of blocks]
  {A proof of Linckelmann's conjecture on outer derivations of blocks}
\begin{document}
\begin{abstract}
Let $B$ be a block of a finite group algebra over a field of positive characteristic.
We prove that if $B$ has positive defect, then $\mathrm{HH}^1(B)\ne0$, as conjectured by Linckelmann.
In fact, the degree-one Batalin--Vilkovisky operator $\mathrm{HH}^1(B)\to Z(B)$ is nonzero.
A minimal-counterexample argument reduces the proof to a question about fusion in quasisimple groups.
We handle the remaining small defect groups using a local criterion involving the projective centre of a central quotient.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:1}
Let $k$ be a field of characteristic $p>0$ and let $G$ be a finite group.
A block of $kG$ is the algebra $B=kGb$ for a primitive central idempotent $b$.
Its defect groups form a conjugacy class of $p$-subgroups of $G$, defined via the Brauer map in Section~\ref{sec:2}.
A block has positive defect if its defect groups are nontrivial. Equivalently, $B$ is nonsemisimple.

The first Hochschild cohomology $\mathrm{HH}^1(B)$ is the space of $k$-linear derivations of $B$ modulo inner derivations.
Fleischmann, Janiszczak and Lempken proved that $\mathrm{HH}^1(kG)\ne0$ when $p$ divides $|G|$ \cite{FJL}.
Linckelmann asked whether $\mathrm{HH}^1(B)\ne0$ for every block $B$ of positive defect \cite[Question~7.4]{Lin18}.
Antrobus, Briggs and Rubio y Degrassi used the degree-one Batalin--Vilkovisky operator to prove
nonvanishing in several families,
including alternating groups, general linear groups and groups of Lie type in defining characteristic \cite{ABR}.
Antrobus subsequently proved the conjecture for $p>5$ and for blocks with abelian defect at every prime \cite{Ant}.
Antrobus, Rubio y Degrassi and Wen proved it for every positive-defect block of a sporadic simple group
\cite[Theorem~3.17]{ARW}.

The standard symmetrizing form on $kG$ sends $(u,v)$ to the coefficient of the identity in $uv$.
Distinct block summands are orthogonal, so this form restricts to a symmetrizing form on $B$.
It identifies $\mathrm{HH}^0(B)=Z(B)$ and $\mathrm{HH}^1(B)$ with the respective duals of
$\mathrm{HH}_0(B)$ and $\mathrm{HH}_1(B)$.
We write $\Delta^1_B$ for the dual of the Connes operator $\mathrm{HH}_0(B)\to\mathrm{HH}_1(B)$ under these identifications,
the Batalin--Vilkovisky operator in degree one.

\begin{mainthm}\label{thm:main}
Let $B$ be a positive-defect block of a finite group algebra over a field of positive characteristic. Then
\[
   \Delta^1_B:\mathrm{HH}^1(B)\longrightarrow Z(B)\quad\text{is nonzero.}
\]
In particular, $\mathrm{HH}^1(B)\ne0$.
\end{mainthm}

Section~\ref{sec:2} recalls Antrobus's fusion criterion and proves the theorem for defect groups of order at most $p^3$.
In Section~\ref{sec:3} we show that a minimal counterexample would produce a block of a quasisimple
group with the same defect group for which the fusion criterion fails.
The appendices show that the defect group of such a quasisimple block has order at most $p^3$.

We write $p'$ for orders prime to $p$, $R'=[R,R]$ for the commutator subgroup, $C_n$ for a cyclic group
of order $n$, and $n_p=p^{v_p(n)}$ for the $p$-part of a nonzero integer $n$.
For a finite abelian group $A$, we write $A_p$ for its Sylow $p$-subgroup.

\section{Local criteria for nonvanishing}\label{sec:2}

For $g\in G$, let $K_g^G=\sum_{u\in g^G}u$ be its conjugacy class sum. Say that $g$ is \emph{detected in
its centralizer} if there is a homomorphism $C_G(g)\to(\mathbb F_p,+)$ which is nonzero on $g$. The
centralizer decomposition and the formula for the operator \cite[Theorem 3.4 and Proposition 4.4]{BKL},
together with compatibility with block projection \cite[Proposition 2.6]{ABR}, give
\begin{equation}\label{eq:1}
\operatorname{im}\Delta^1_{kGb}=\operatorname{span}_k\{bK_g^G:g\text{ is detected in its centralizer}\}.
\end{equation}
The degree-one summand supported on $g^G$ consists of homomorphisms $f:C_G(g)\to k^+$. Its image
consists of the elements $f(g)K_g^G$ as $f$ varies. Multiplication by $b$ projects these images onto the
block. The existence of such an $f$ with $f(g)\ne0$ can be tested over $\mathbb F_p$. Every $f$ factors
through the elementary abelian quotient of $C_G(g)$ by its commutators and $p$th powers, and linear
functionals to $\mathbb F_p$ separate points of this quotient.

Let $D\ne1$ be a defect group of $b$. Over an algebraic closure $\bar k$, write $b=\sum_i c_i$ as a sum of block
idempotents. Since $\operatorname{Br}_D$ retains the coefficients on $C_G(D)$,
$0\ne\operatorname{Br}_D(b)=\sum_i\operatorname{Br}_D(c_i)$ in $\bar k C_G(D)$.
Choose $c_i$ with nonzero Brauer image. Assuming Theorem~\hyperref[thm:main]{A} over $\bar k$,
\eqref{eq:1} for this positive-defect block gives a detected $g$ with $0\ne c_iK_g^G=c_i(bK_g^G)$.
Thus $bK_g^G\ne0$ in $kG$, and the same $\mathbb F_p$-valued homomorphism gives $\Delta^1_B\ne0$ by \eqref{eq:1}.
Henceforth $k$ is algebraically closed.

\subsection{A sufficient condition on fusion}
For a $p$-subgroup $U\le G$, the Brauer map $\operatorname{Br}_U:(kG)^U\to kC_G(U)$ discards the terms
outside $C_G(U)$. It is an algebra homomorphism on the subalgebra fixed by conjugation by $U$. A
\emph{$b$-Brauer pair} $(U,c)$ consists of $U$ and a block idempotent $c$ of $kC_G(U)$ with
$c\operatorname{Br}_U(b)=c$. Fix a maximal pair $(D,e_D)$. Its first component $D$ is a defect group of
$b$. Equivalently, the defect groups are the $p$-subgroups $D$ maximal subject to
$\operatorname{Br}_D(b)\ne0$. For each $Q\le D$ there is a unique block $e_Q$ such that $(Q,e_Q)\le
(D,e_D)$ in the usual order on Brauer pairs. The \emph{block fusion system} $\mathcal F$ has the
subgroups of $D$ as objects. An isomorphism $Q\to Q'$ belongs to $\mathcal F$ precisely when it is
induced by conjugation by an element of $G$ sending $(Q,e_Q)$ to $(Q',e_{Q'})$. The other morphisms are
composites of such isomorphisms and inclusions.

A subgroup $Q\le D$ is \emph{fully centralized} if $|C_D(Q)|$ is maximal among its $\mathcal
F$-conjugates. Write $\Phi(R)=R^p[R,R]$ for the Frattini subgroup of a finite $p$-group $R$. Following
Antrobus, we call $a\in D$ a \emph{fusion non-Schur element} if $\langle a\rangle$ is fully centralized
and $a\notin\Phi(C_D(a))$. Write $\operatorname{NS}(\mathcal F)$ for the condition
\begin{equation}\label{eq:2}
\text{there exists a fusion non-Schur element in }D.
\end{equation}
Antrobus constructs from such an $a$ an element $g$ detected in its centralizer with $bK_g^G\ne0$
\cite[proof of Theorem 1.5]{Ant}. Thus (2) implies $\Delta^1_B\ne0$ by (1). Every positive-defect block
at $p>5$ satisfies (2) \cite[Theorem 1.6]{Ant}.

\begin{lemma}\label{thm:2.1}
Let $D\ne1$, let $D'=[D,D]$, and let $\exp(D)$ be the largest order of an element of $D$. If
$Z(D)\not\subseteq\Phi(D)$ or $\exp(D')<\exp(D)$, then $\operatorname{NS}(\mathcal F)$ holds. In
particular it holds for abelian $D$, and for $p=2$ whenever $\Phi(D)$ is abelian.
\end{lemma}

\begin{proof}
A central element outside $\Phi(D)$ has centralizer $D$, so it satisfies (2). This covers the nontrivial
abelian case. For the exponent criterion \cite[Proposition 5.1(iii)]{Ant}, write $\exp(D)=p^m$, choose
an element of this order, and replace it by a fully centralized fusion conjugate $a$. Write $R=C_D(a)$.
If $a\in\Phi(R)$, the image of $a$ in $R/R'$ is a $p$th power. Thus $a=y^p v$ with $y\in R$ and $v\in
R'\le D'$. The factors commute because $a$ centralizes $y$. Both are killed by $p^{m-1}$, contrary to
the order of $a$. Finally, for $p=2$ the quotient of $D$ by the subgroup generated by squares has
exponent at most two and hence is abelian. The squares therefore generate $\Phi(D)$. If $\Phi(D)$ is
abelian, these commuting generators have orders at most $\exp(D)/2$. The same bound holds for the
exponent of $D'\le\Phi(D)$.
\end{proof}

We will also use the exponent criterion for wreath products. Write $U\wr C_p=U^p\rtimes C_p$, where a
generator $\sigma$ of $C_p$ cyclically permutes the factors. The commutator subgroup lies in the base
$U^p$. Every $p$th power lies there as well, whereas $((u,1,\ldots,1)\sigma)^p=(u,\ldots,u)$. Taking $u$
of largest order gives
\begin{equation}\label{eq:3}
\exp((U\wr C_p)')\le\exp(U)< p\exp(U)=\exp(U\wr C_p)
\end{equation}
for every finite $p$-group $U$. The strict inequality between derived and full exponent is preserved
under products of nontrivial $p$-groups having that property, since the exponent of the product is the
largest factor exponent.

\subsection{Detection using a central quotient}
For a finite-dimensional algebra $A$ identify $Z(A)$ with $\operatorname{End}_{A\text{-}A}(A)$ by
evaluation at $1$. The \emph{projective centre} is the ideal of maps factoring through a projective
$A$-bimodule. The quotient by this ideal is the \emph{stable centre}.

\begin{lemma}\label{thm:2.2}
Let $x\ne1$ be a $p$-element, $U=\langle x\rangle$, and $H=C_G(x)$. Let $(U,c)$ be a $b$-Brauer pair.
Since $U$ is central in $H$, the image $\bar c$ of $c$ in $k(H/U)$ is a block idempotent
\cite[Proposition 4.7]{Ant}. If the projective centre of $k(H/U)\bar c$ is nonzero, then
$\Delta^1_{kGb}\ne0$.
\end{lemma}

\begin{proof}
We first explain how a class sum in $kHc$ can be used in $kGb$. Every group element $v$ has a unique
expression as a product of commuting elements $v_pv_{p'}$ of $p$-power and prime-to-$p$ orders,
respectively. Let $\pi_x:Z(kH)\to Z(kH)$ keep the terms with $v_p=x$. Since $x$ is central in $H$, this
is a projection onto a $p$-section. It commutes with multiplication by any sum of block idempotents of
$kH$ \cite[Proposition 2.2]{Ant}. In particular it commutes with multiplication by
$\operatorname{Br}_U(b)$. For a $p'$-element $t\in H$, the $p$-part of $h(xt)h^{-1}$ is $hxh^{-1}$.
Consequently, the members of $(xt)^G$ whose $p$-part equals $x$ are precisely the elements of $x\,t^H$,
and all belong to $H$. Multiplicativity of the Brauer map and $c\operatorname{Br}_U(b)=c$ now give
\begin{equation}\label{eq:4}
c\,\pi_x\bigl(\operatorname{Br}_U(bK_{xt}^G)\bigr)=c\operatorname{Br}_U(b)\,xK_t^H=xcK_t^H.
\end{equation}
Thus $cK_t^H\ne0$ implies $bK_{xt}^G\ne0$.

Set $\bar H=H/U$. The projective centre of $k\bar H$ is the image of the relative trace
$v\mapsto\sum_{h\in\bar H}hvh^{-1}$ \cite[Lemma 3.2(iv)]{KL}. Its projection by $\bar c$ is the
projective centre of $k\bar H\bar c$, since bimodule factorizations extend to and restrict from the
factors of a product algebra. The trace of $\bar t\in\bar H$ is $|C_{\bar H}(\bar t)|K_{\bar t}^{\bar
H}$. By hypothesis there is consequently some $\bar t$ such that $p\nmid|C_{\bar H}(\bar t)|$ and $\bar
cK_{\bar t}^{\bar H}\ne0$. In particular $\bar t$ has order prime to $p$.

The coset $\bar t$ has a unique lift $t$ of prime-to-$p$ order. Indeed, the $p'$-part of any lift is
such a lift, and multiplying it by a nonidentity element of the central $p$-group $U$ produces an
element with nontrivial $p$-part. This uniqueness is compatible with conjugation. Hence $t^H\to\bar
t^{\bar H}$ is a bijection and $C_H(t)$ is the inverse image of $C_{\bar H}(\bar t)$. The class sum
$cK_t^H$ maps to $\bar cK_{\bar t}^{\bar H}\ne0$. Moreover $U$ is a central Sylow $p$-subgroup of
$L=C_H(t)=C_G(xt)$. The last equality follows because $x,t$ are powers of $xt$. The group transfer $L\to
U$ sends a central element of $U$ to its $[L:U]$th power, by the coset formula for transfer. Composing
with $U\to U/U^p\cong(\mathbb F_p,+)$ therefore detects the generator $x$, and also detects $xt$ since
$t$ has prime-to-$p$ order. Equations (4) and (1) finish the proof.
\end{proof}

\subsection{Defect groups with commutator subgroup of order at most \texorpdfstring{$p$}{p}}
The fusion system of a block is saturated. We recall the extension property that we use \cite[Part I,
Section 2]{AKO}. If $\varphi:Q\xrightarrow{\sim}Q'$ is a fusion isomorphism with fully centralized
target, it extends to a fusion morphism $N_\varphi\to D$, where
\[
N_\varphi=\{g\in N_D(Q):\varphi c_g\varphi^{-1}\in\operatorname{Aut}_D(Q')\}.
\]
Here $c_g$ is conjugation by $g$ on $Q$, and $\operatorname{Aut}_D(Q')$ consists of conjugations by
$N_D(Q')$. In particular $C_D(Q)\le N_\varphi$.

\begin{theorem}\label{thm:2.3}
Suppose $p$ is odd and $B$ has extraspecial defect group $P$ of order $p^3$ and exponent $p$. Then $\Delta^1_B\ne0$.
\end{theorem}

\begin{proof}
Let $Z=Z(P)=P'=\langle x\rangle$ have order $p$. The commutator induces a nondegenerate alternating
pairing on the plane $V=P/Z$ with values in $Z$. Indeed its radical is $Z(P)/Z=0$. The induced
isomorphism $\bigwedge^2 V\to Z$ identifies the action of any automorphism on $Z$ with the determinant
of its action on $V$. For $a\notin Z$, the space perpendicular to $aZ$ in $V$ is the line through $aZ$,
so $C_P(a)=\langle a,Z\rangle$ is elementary abelian of order $p^2$. If some such $a$ has no central
fusion conjugate, all its fusion conjugates have centralizers of order $p^2$. Then $a$ satisfies (2). We
may henceforth assume that every $a\notin Z$ has a fusion conjugate in $Z$.

Fix a maximal subgroup $A$ of $P$ and $a\in A\setminus Z$. Then $A=C_P(a)$. A fusion isomorphism sending
$a$ into $Z$ has fully centralized target, so it extends over $A$ to an isomorphism $\beta:A\to A'$ for
another maximal subgroup $A'$. In the plane $A$, conjugation by $P$ gives the full group of $p$
transvections (including the identity) acting trivially on $Z$ and $A/Z$. Indeed its order is
$|P:C_P(A)|=p$, and any such matrix is determined by one off-diagonal entry. In particular its common
fixed line is $Z$. Conjugating $\operatorname{Aut}_P(A')$ back to $A$ by $\beta$ gives another subgroup
of $\operatorname{Aut}_{\mathcal F}(A)$ of the same form, with fixed line $\beta^{-1}(Z)=\langle
a\rangle$. In the basis given by these two lines the subgroups are respectively all upper and all lower
unitriangular matrices. These generate $\mathrm{SL}_2(\mathbb F_p)$ by elementary row operations. Thus
$-I_A\in\operatorname{Aut}_{\mathcal F}(A)$.

Every maximal subgroup of $P$ is self-centralizing, so $A$ is fully centralized. Since $A\lhd P$ and
$-I_A$ commutes with $\operatorname{Aut}_P(A)$, the extension formula above gives $N_{-I_A}=P$.
Consequently $-I_A$ extends to $\sigma_A\in\operatorname{Aut}_{\mathcal F}(P)$. Its induced map on $V$
has determinant $-1$, since $\sigma_A$ inverts $Z$. It is $-1$ on the line $A/Z$, so the other
eigenvalue is $1$. These eigenvalues are distinct for odd $p$. For two distinct maximal subgroups, the
resulting maps on $V$ have different $(-1)$-eigenlines. Their quotient therefore gives a nonidentity map
on $V$, induced by a fusion automorphism of $P$ which fixes $Z$ pointwise.

Let $(Z,c)\le(P,e_P)$ and set $H=C_G(x)$. The group $Z$ is fully centralized, so $kHc$ has defect
$C_P(Z)=P$ and fusion system $C_{\mathcal F}(Z)$ \cite[Propositions 2.7 and 2.9]{Ant}. Its morphisms are
the fusion maps extendible over $Z$ so as to fix $Z$ pointwise. Since $Z$ is central in $H$, the image
block $k(H/Z)\bar c$ has defect group $V$ and fusion system $C_{\mathcal F}(Z)/Z$ \cite[Proposition
4.7]{Ant}. The inertial quotient of a block with abelian defect is the fusion automorphism group of its
full defect group. Here it is the image $E$ on $V$ of those members of $\operatorname{Aut}_{\mathcal
F}(P)$ that fix $Z$ pointwise. We have proved $E\ne1$. Moreover $E\le\mathrm{SL}(V)$, and $E$ has order
prime to $p$ since the Sylow axiom of saturation gives $\operatorname{Aut}_V(V)=1$ as a Sylow
$p$-subgroup. Each $e\in E$ acts semisimply over an algebraic closure. If it fixes a nonzero vector then
its two eigenvalues are $1$, since its determinant is $1$. Thus $e=1$, proving that $E$ acts freely on
$V\setminus\{0\}$.

By Kessar--Linckelmann \cite[Theorem 1.2]{KL}, this free action makes the stable centre of $k(H/Z)\bar
c$ symmetric. By the theorem of Okuyama--Tsushima \cite[Theorems 3 and 5]{OT}, a block with abelian
defect has symmetric ordinary centre exactly when its inertial quotient is trivial. Here $E\ne1$, so the
ordinary centre is not symmetric. Its quotient by the projective centre is symmetric, forcing the
projective centre to be nonzero. Apply Lemma~\ref{thm:2.2}.
\end{proof}

\begin{corollary}\label{thm:2.4}
If $D\ne1$ and $|D'|\le p$, then $\Delta^1_B\ne0$. In particular this holds for every nontrivial defect
group of order at most $p^3$.
\end{corollary}

\begin{proof}
The abelian case follows from Lemma~\ref{thm:2.1}. Otherwise $|D'|=p$. It is central because a $p$-group
acts trivially on a normal subgroup of order $p$. The same lemma settles the case $\exp(D)>p$. If
$\exp(D)=p$, noncommutativity forces $p$ odd and $\Phi(D)=D'$. If any central element lies outside
$\Phi(D)$ the lemma again applies. This leaves $Z(D)=D'=\Phi(D)$ of order $p$, which is precisely the
definition of an extraspecial group.

The commutator now makes $D/Z(D)$ a nondegenerate alternating space of dimension $2n$ over $\mathbb
F_p$. For $n=1$ the preceding theorem applies. For $n\ge2$ take $a\notin Z(D)$ and put $R=C_D(a)$. The
image of $R$ is the hyperplane perpendicular to $aZ(D)$. Its radical is the line spanned by $aZ(D)$, so
the restricted form has rank $2n-2>0$. Hence $R'\ne1$ and therefore $R'=D'$. As $R$ has exponent $p$,
this gives $\Phi(R)=D'=\Phi(D)$. Map $a$ to a fully centralized fusion conjugate $a'$. The extension
axiom gives an injection $\psi:R\to D$ carrying $a$ to $a'$. Every homomorphism of finite $p$-groups
carries their powers and commutators to powers and commutators. Thus $\psi(\Phi(R))\le\Phi(D)$, with
equality by injectivity and the common order $p$. Now $a\notin\Phi(R)$, whence $a'\notin\Phi(D)$ by
injectivity. Since $\Phi(C_D(a'))\le\Phi(D)$, we obtain (2). Finally a nonabelian $p$-group needs at
least two generators, so $|D:\Phi(D)|\ge p^2$. If $|D|\le p^3$, this implies $|D'|\le|\Phi(D)|\le p$.
\end{proof}

\section{Reduction to a single component}\label{sec:3}

Throughout this section $k$ is algebraically closed. We show that a counterexample to degree-one
detection forces a very specific obstruction in a quasisimple group. Recall that a finite group $L$ is
quasisimple if $L=[L,L]$ and $L/Z(L)$ is nonabelian simple. Earlier reductions to quasisimple groups use
additional hypotheses on the fusion system or the prime \cite[Theorem 1.5]{ST} \cite[Proposition
4.11]{Ant}. Here the minimality argument uses the rank of the degree-one operator.

\begin{theorem}\label{thm:3.1}
Fix a prime $p$. If there exists a positive-defect block $B$ with $\Delta^1_B=0$, there exists a
positive-defect block $d$ of a quasisimple group $L$ with $p\nmid |Z(L)|$ such that
$\operatorname{NS}(\mathcal F_d)$ fails. The defect group of $d$ can be taken to be the defect group of
a positive-defect block with $\Delta^1=0$.
\end{theorem}

For a finite-dimensional $k$-algebra $A$ let $\beta(A)$ denote the rank of
$B_0:\operatorname{HH}_0(A)\to\operatorname{HH}_1(A)$, the degree-zero Connes operator. For our blocks
this equals $\operatorname{rank}\Delta^1$. Morita equivalence preserves $\beta$ by invariance of the
Hochschild mixed complex \cite[Chapters 1--2]{Lod}. We need one further observation.

\begin{lemma}\label{thm:3.2}
Let $A\to C$ be a unital algebra homomorphism whose image contains the Jacobson radical of $C$. Then $\beta(A)\geq\beta(C)$.
\end{lemma}
\begin{proof}
The images of $\operatorname{rad} C$ and of primitive idempotents span $\operatorname{HH}_0(C)=C/[C,C]$.
Indeed, modulo the radical, each simple factor is a full matrix algebra over $k$ and its cocentre is
spanned by the class of one diagonal matrix unit, which lifts to an idempotent. The Connes operator
kills idempotents, by naturality for $k\times k\to C$ sending $(1,0)$ to the given idempotent. Thus
every class in its image comes from the radical and lifts by naturality.
\end{proof}

A surjection of algebras in particular satisfies the preceding lemma. We will apply this to quotients in
which the action of a normal subgroup has been made semisimple.

Write $Z_0(H)=O_{p'}(Z(H))$, the prime-to-$p$ part of the centre of a finite group $H$, and put
$\mu(H)=[H:Z_0(H)]$. For $U\leq H$ put $J_U=\operatorname{rad}(kU)$.

\begin{lemma}\label{thm:3.3}
Let $U\unlhd H$. Each block summand of $kH/J_UkH$ is Morita equivalent to a block of a finite group
$H_1$ with $\mu(H_1)\leq[H:U]$.
\end{lemma}
\begin{proof}
Conjugation by $H$ preserves $J_U$ since it acts by algebra automorphisms on $kU$. Thus $J_UkH=kHJ_U$ is
a two-sided ideal. Set $A=kH/J_UkH$. Decomposing $kH$ into cosets of $U$ gives a grading of $A$ by
$H/U$, with the image of any coset representative a unit in that degree. Its degree-one component is the
product of the simple matrix factors of $kU/J_U$. The sums of their central idempotents over $H$-orbits
split $A$ into ideals. In one such ideal any one factor idempotent $e$ is full, since its conjugates sum
to the identity there. Thus the ideal is Morita equivalent to $eAe$.

Put $P=\operatorname{Stab}_H(e)/U$ and $S=e(kU/J_U)\cong M_d(k)$. Only the degrees in $P$ occur in the
corner. For each $v\in P$ choose a representative $h$ in the stabilizer. Conjugation by the unit $eh$
acts on $S$ by an inner automorphism. Multiplying $eh$ by a unit of $S$ gives a homogeneous unit $w_v$
commuting with $S$, with $w_1=e$. The component has the form $Sw_v$, and
$w_vw_tw_{vt}^{-1}=\alpha(v,t)e$ for a scalar $\alpha(v,t)\in k^\times$. Associativity says $\alpha$ is
a normalized cocycle. Hence $eAe\cong M_d(k)\otimes k_\alpha P$.

To realize this twisted algebra in a group algebra, put $m=|P|$ and $f(v)=\prod_{t\in P}\alpha(v,t)$.
The cocycle identity gives $\alpha(v,t)^m=f(v)f(t)/f(vt)$. Choose $a(v)^m=f(v)$, with $a(1)=1$.
Replacing $w_v$ by $w_v/a(v)$ makes all values of $\alpha$ roots of unity of order dividing $m$. They
generate a finite cyclic $p'$-group $Z\leq k^\times$. On $H_1=Z\times P$ put
$(z,v)(z',t)=(zz'\alpha(v,t),vt)$. The summand of $kH_1$ for the inclusion character of $Z$ identifies
with $k_\alpha P$ as follows. The primitive central idempotent of $kZ$ belonging to this character is
$e_Z=|Z|^{-1}\sum_{z\in Z}z^{-1}(z,1)$, where the coefficient $z^{-1}$ is a scalar in $k$. The elements
$e_Z(1,v)$ are a basis of $e_ZkH_1$ and have multiplication constants $\alpha(v,t)$. Finally
$\mu(H_1)\leq |P|\leq[H:U]$.
\end{proof}

Suppose now that $B=kGb$ is a positive-defect block with $\beta(B)=0$ for which $\mu(G)$ is minimal.
Throughout this section write $Z_0=Z_0(G)$. Two consequences of minimality will be used.

\begin{lemma}\label{thm:3.4}
If $Z_0<U\unlhd G$, then $(kG/J_UkG)b$ is semisimple and $D\leq U$ for every defect group $D$ of $B$.
Every block of a normal subgroup covered by $B$ is $G$-stable. Here $B$ covers a block with idempotent
$c$ if $bc\neq 0$.
\end{lemma}
\begin{proof}
Each block of the displayed quotient is a quotient of $B$. A nonsemisimple summand would, by Lemmas 3.2
and 3.3, give a positive-defect counterexample with parameter at most $[G:U]<\mu(G)$. Recall that a
module is relatively $U$-projective if it is a direct summand of a module induced from $U$. A vertex of
an indecomposable module is a minimal $p$-subgroup for which this holds. Green's vertex theorem gives a
simple $B$-module $V$ with vertex $D$ \cite[Theorem 12]{Gre}. Vertices are unique up to conjugacy, and
if $V$ is relatively $U$-projective then $U$ contains a conjugate of $D$. The ideal $J_UkG$ is nilpotent
since $(J_UkG)^m=J_U^m kG$ for every $m$. Thus $V$ factors through the displayed semisimple summand, so
is projective over $kG/J_UkG$. On restriction of scalars this algebra is the induced module
$kG\otimes_{kU}(kU/J_U)$. Hence $V$ is relatively $U$-projective, forcing its vertex into $U$ by
normality.

For the last assertion let $c$ be a covered block, with stabilizer $T$. Let $f=\sum_{c'\in G\cdot c}c'$
be the sum of the distinct conjugates of $c$.
They are orthogonal and permuted by $G$, so $f$ is a central idempotent of $kG$.
Since $bc\ne0$ and $fc=c$, we have $bf\ne0$ and hence $bf=b$ by the primitivity of $b$.
The ideal of $kGf$ generated by $c$ contains all its conjugates, whose sum is $f$, so $c$ is full in $kGf$.
Likewise, $bc$ is full in $B$: conjugation by the units $bg$, for $g\in G$, shows that the ideal it
generates contains all $bc'$, whose sum is $b$. Furthermore $cgc=0$ for $g\notin T$, by orthogonality of
$c$ and $gcg^{-1}$. Taking the corner therefore gives $c(kG)c=c(kT)c$. Since $c$ is central in $kT$,
this corner is the summand $kTc$ of $kT$.
The full-corner equivalence for $kGf$ sends $b$ to the primitive central idempotent $bc$ of $kTc$.
Consequently $B$ is Morita equivalent to a block of $T$. As $Z_0\leq Z_0(T)$, a proper stabilizer would
again contradict minimality.
\end{proof}

Choose a minimal nontrivial normal subgroup $N/Z_0$ of $G/Z_0$. Lemma~\ref{thm:3.4} gives $D\leq N$.
Since $Z_0$ has $p'$-order, $D\cap Z_0=1$. Thus $D$ embeds in $N/Z_0$.
If $N/Z_0$ were abelian, $D$ would be abelian. Choose $a\in D\setminus D^p$, which is possible because $D\ne1$.
Every fusion conjugate of $a$ in $D$ has centralizer $D$, so $\langle a\rangle$ is fully centralized.
Also $a\notin D^p=\Phi(D)=\Phi(C_D(a))$. Hence $a$ satisfies (2). This contradicts $\beta(B)=0$.

Thus $N/Z_0$ is a direct product of isomorphic nonabelian simple groups, permuted transitively by $G$.
If $U_i$ is the preimage in $N$ of the $i$th factor, put $L_i=U_i'$. As the factor is perfect,
$U_i=Z_0L_i$, whence $L_i'=L_i$ and $L_i/Z(L_i)$ is that simple factor. Different $L_i$ commute:
$[U_i,U_j]\leq Z_0$, so for fixed $v\in U_j$ the commutator with $v$ is a homomorphism on $U_i$ and
kills $U_i'$. We have obtained
\[
N=Z_0L_1\cdots L_s.
\]
Let $c$ be a block of $N$ covered by $B$. It is $G$-stable by Lemma~\ref{thm:3.4}. Thus $c$ is a central
idempotent in $kG$ and $bc=b$. In particular $c$ is the unique covered block of $N$. Conjugation by $N$
on $L_i$ is inner because $Z_0$ is central and the other $L_j$ commute with $L_i$.
Hence the block idempotents of $kL_i$ are central in $kN$. They are orthogonal and sum to $1$, so
there is a unique block idempotent $d_i$ of $kL_i$ with $d_ic=c$. Since $G$ fixes $c$, conjugation permutes
these idempotents along with their components. The $d_i$ are permuted transitively. The defect of $c$ is
$D$, by \cite[Proposition 4.9(i)]{Ant} and $D\leq N$.

Suppose some $d_i$ has defect zero. By transitivity they all do, so every $kL_i d_i$ is a full matrix algebra over $k$.
Since the factors commute and $c$ is a central idempotent, multiplication gives a $k$-algebra homomorphism
\[
  kZ_0\otimes_k\bigotimes_{i=1}^{s} kL_i d_i
    \longrightarrow kNc,\qquad
  z\otimes a_1\otimes\cdots\otimes a_s\longmapsto za_1\cdots a_s c.
\]
It is surjective. Indeed, write $n=z\ell_1\cdots\ell_s$ for $n\in N$, with $z\in Z_0$ and $\ell_i\in L_i$.
Then $z\otimes\ell_1d_1\otimes\cdots\otimes\ell_sd_s$ maps to $nc$, since $d_ic=c$ for every $i$.
The elements $nc$ span $kNc$. As $Z_0$ is abelian of $p'$-order and $k$ is algebraically closed,
$kZ_0$ is a product of copies of $k$. The source is therefore a product of full matrix algebras, and its
quotient $kNc$ is semisimple. This contradicts the fact that $c$ has defect group $D\ne1$. In particular
all $d_i$ have positive defect.

\begin{proposition}\label{thm:3.5}
In a minimal counterexample, $s=1$.
\end{proposition}
\begin{proof}
Suppose $s>1$. Fix $L=L_1$, put $T=N_G(L)$ and let $M=Z_0L_2\cdots L_s$. Then $M\unlhd T$, $LM=N$,
$[G:T]=s$, and $L\cap M$ is central of $p'$-order. We construct a representation of $B$ by matrices over
an algebra attached to $T/M$. The point of passing to $T$ is that $T$ fixes the first component, so its
action can retain the radical from $L$ while killing the radicals from the other components.

\smallskip
\noindent\textit{The coefficient algebra.}

Choose a simple $B$-module $V$ and a simple $kT$-submodule $W\subseteq V|_T$. The nilpotent ideal
$J_MkT$ kills $W$. Let $C$ be the block summand of $kT/J_MkT$ acting on $W$, and let $I$ be the image of
$J_LkT$ in $C$. This is a nilpotent ideal. Since $d_1c=c$ and $cb=b$, we have $d_1b=b$ and $d_1$ acts as
1 on $V$, hence on $W$. The idempotent $d_1$ is $T$-invariant by its uniqueness for $L$ and $c$. Its
image is therefore central in the quotient, so it acts as the identity on the whole block $C$ containing
$W$.

As a left $kL$-module, $C$ is projective. In fact it is a summand of $kT/J_MkT$, a sum over $T/N$ of
copies of the $kL$-module
\[
kN/J_MkN\cong kL\otimes_{k(L\cap M)}(kM/J_M).
\]
The isomorphism is multiplication (choose representatives of $L/(L\cap M)$), and $k(L\cap M)$ is
semisimple. No simple $kLd_1$-module is projective, since $d_1$ has positive defect: a projective simple
of a symmetric algebra is also injective and forms a semisimple block by itself. It follows that
$\operatorname{soc}_{kL}(C)\subseteq J_L C=I$. Indeed a simple submodule having nonzero image in the
semisimple top would split off, by composing projection to the top with a retraction onto its image. In
particular
\begin{equation}\label{eq:5}
Ia=0\quad(a\in C)\qquad\Longrightarrow\qquad a\in\operatorname{soc}_{kL}(C)\subseteq I\subseteq J(C),
\end{equation}
where $J(C)=\operatorname{rad}C$. This also shows $I\neq 0$, since $C\neq 0$ has nonzero socle.

\smallskip
\noindent\textit{Matrix entries from the first component.} Use the free right $C$-module
$kG\otimes_{kT}C$ to define $\rho:kG\to M_s(C)$ by left multiplication. We first show that $\rho(kG)$
contains $M_s(I)$. Choose left coset representatives $g_1=1,g_2,\ldots,g_s$ of $T$. Since $N$ is normal
and contained in $T$, every element of $L$ acts diagonally. For $u\in J_L$ its $j$th entry is the image
of $g_j^{-1}ug_j$. If $j>1$, this belongs to $J_{L_i}$ for a component $L_i$ of $M$ and hence to $J_M$:
$L_i\unlhd M$, so its radical generates a nilpotent ideal of $kM$. Only the first diagonal entry can
survive. Multiplying on the right by $\rho(kT)$ gives the entire ideal $I$ in position $(1,1)$ alone.
For an elementary matrix $aE_{11}$ so obtained, $\rho(g_i)(aE_{11})\rho(g_j^{-1})=aE_{ij}$ in the chosen
coset basis. This proves the inclusion.

\smallskip
\noindent\textit{The block action.} We claim that $e=\rho(b)$ is the identity matrix. It commutes with
$M_s(I)$, so $I$ annihilates every off-diagonal entry of $e$ on the left, by commuting with the diagonal
matrices $aE_{ii}$ for $a\in I$. These entries therefore lie in $J(C)$ by (5). The entry $e_{11}$
commutes with all of $C$, since $\rho(kT)$ preserves the first coordinate and its complement, and
induces all of $C$ there. Every $e_{ii}$ equals $e_{11}$ by commutation with $\rho(g_i)$, since
$\rho(g_i)$ carries the first basis vector to the $i$th one and permutes the other coordinates with
invertible entries. The centre of the block $C$ is local, with residue field $k$; its radical consists
of central nilpotents and hence is contained in $J(C)$. Thus $e$ reduces to a scalar idempotent modulo
$M_s(J(C))$. Either $e$ or $1-e$ belongs to this nilpotent ideal, so $e$ is 0 or 1. Finally $W$ is a
quotient of the regular module $C$, and $kG\otimes_{kT}W$ surjects onto $V$ by Frobenius reciprocity.
Since $bV=V$, we get $e=1$.

\smallskip
\noindent\textit{Identifying the radical.} It remains to identify $I$. Because $L$ and $M$ commute and
generate $N$, we have $J_N=J_LkN+J_MkN$: the two ideals on the right are nilpotent, and the quotient is
an image of the semisimple algebra $(kL/J_L)\otimes_k(kM/J_M)$. Thus $C/I$ is a direct summand of
$kT/J_NkT$. For each simple $C/I$-module $S$, the module $kG\otimes_{kT}S$ is annihilated by $J_N$ and
belongs to $B$ because $\rho(b)=1$. By Lemma~\ref{thm:3.4} it is projective over $kG/J_NkG$. This last
algebra is a free left $kT/J_NkT$-module by the coset decomposition and normality of $N$. As a bimodule
over $kT/J_NkT$, it splits as the summand $kT/J_NkT$ and the span of the images of elements outside $T$.
Tensoring this decomposition with $S$ shows that $S$ is a summand of the restricted induced module. Thus
$S$ is projective over $kT/J_NkT$ and over its summand $C/I$. Every simple $C/I$-module is projective,
so $C/I$ is semisimple and $I=J(C)$.

Now $\rho(B)$ contains all of $M_s(J(C))$. Lemma~\ref{thm:3.2} and Morita invariance give
$0=\beta(B)\geq\beta(C)$. But $I\neq 0$, so $C$ is nonsemisimple. By Lemma~\ref{thm:3.3} it is Morita
equivalent to a positive-defect block of a group with parameter at most $[T:M]<[G:Z_0]$. This
contradicts minimality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:3.1}]
By Proposition~\ref{thm:3.5}, $N=Z_0L$ with $L$ quasisimple of $p'$-centre. As $N/L$ has $p'$-order and
$D\leq N$, we have $D\leq L$. The covered block $d$ of $L$ has defect $D$. For a normal subgroup
containing $D$, Antrobus proves that (2) for a covered block implies (2) for $B$ \cite[Proposition
4.9(v)]{Ant}. If $\operatorname{NS}(\mathcal F_d)$ held, this implication and \cite[Theorem 1.5 and its
proof]{Ant} would give $\Delta^1_B\neq 0$. Thus $d$ has the asserted properties.
\end{proof}

\begin{proof}[Proof of Theorem~{\hyperref[thm:main]{A}}]
Suppose some positive-defect block has $\Delta^1=0$. Theorem~\ref{thm:3.1} then supplies a
positive-defect block $B_0$ with $\Delta^1_{B_0}=0$ and a quasisimple block with the same defect group
$D$ for which (2) fails. Theorem~\ref{thm:D.1}, proved in the appendices, gives $|D|\leq p^3$. But
Corollary~\ref{thm:2.4} applies directly to $B_0$ and gives $\Delta^1_{B_0}\neq 0$. This is a
contradiction.
\end{proof}

\appendix

\section{Detecting elements by torus characters}\label{sec:A}

The goal of the appendices is Theorem~\ref{thm:D.1}, which bounds the defect groups of quasisimple
blocks that fail (2). A block has \emph{maximal defect} if its defect groups are Sylow $p$-subgroups. In
that case one element detected in its group centralizer works for every such block. For smaller
defect we work with the defect group of the specified block.

For a finite group of Lie type, $\mathbf G$ denotes a connected reductive algebraic group, $F$ its
Frobenius (or Steinberg) endomorphism, and $\mathbf G^F$ its finite group of fixed points. The defining
characteristic divides the size $q$ of the ground field. A cocharacter of a torus is a homomorphism
from the multiplicative group into it; a character goes in the opposite direction. Their pairing
is the integer $m$ for which their composite is $t\mapsto t^m$. This converts the search for an element
and a detecting homomorphism into arithmetic with roots.

Suppose $x$ is a $p$-element of $G$ and some homomorphism $C_G(x)\to C_p$ is nonzero on $x$. Any
block whose defect group contains a conjugate of $x$ satisfies $\operatorname{NS}$: take a fully centralized block
conjugate and restrict the transported homomorphism to its centralizer in the defect group. In
particular one such $x$ works for every maximal-defect block. A witness in a central $p'$-quotient
works upstairs too, by lifting $x$ to the unique $p$-element in its coset. Conversely, the centralizer
of this lift maps onto the centralizer downstairs by uniqueness of the lift. A detecting map
upstairs kills the central kernel and therefore descends.

We next construct detecting homomorphisms in a simply connected semisimple group $G=\mathbf G^F$.
Write $X$ and $Y$ for the character and cocharacter lattices of an $F$-stable maximal torus $\mathbf T$. For
a root $\alpha\in X$ its coroot is $\alpha^\vee\in Y$, and $\langle\alpha,\alpha^\vee\rangle=2$. Write
$s_\alpha$ for the reflection $v\mapsto v-\langle\alpha,v\rangle\alpha^\vee$
on $Y$. In the ordinary split and graph-twisted types, the Frobenius on the cocharacters of a
rational maximal torus of Weyl type $w$ is conjugate to $qw\tau$, where $\tau$ is the defining diagram
automorphism. Every Weyl type occurs. For $x=v(\zeta)$ with $\zeta$ of order $m$ prime to $q$, a root $\gamma$
centralizes $x$ exactly when $m\mid\langle\gamma,v\rangle$. The semisimple centralizer $\mathbf
C=C_{\mathbf G}(x)$ is connected. A
torus character $\lambda$ perpendicular to its coroots extends to $\mathbf C$, because the coroot subtori generate
the maximal torus of $[\mathbf C,\mathbf C]$. Indeed the quotient of $\mathbf C$ by its derived group is a torus and is
also the quotient of $\mathbf T$ by $\mathbf T\cap[\mathbf C,\mathbf C]$. If it takes $\mathbf C^F$ into
the cyclic group $\mu_h$ of $h$th roots of
unity and $\lambda(x)$ has order $h_p$, then $\lambda(x)$ has nonzero image in $\mu_h/(\mu_h)^p\cong
C_p$ when $p\mid h$. Here
we use the fact that the $p$-part of a cyclic group of order $h$ has exponent $h_p$. The root-system
description of the semisimple centralizer and the rational parametrization of maximal tori are
given in \cite[Chapters 14 and 25]{MT}.

\begin{lemma}\label{thm:A.1}
Let $\mathbf G$ be semisimple simply connected, and use an $F$-stable maximal torus. The
following constructions give a $p$-element $x$ and a character of $C_{\mathbf G}(x)^F$ detecting $x$ modulo $p$th
powers. A condition on the torus action refers to $F$ on cocharacters.
\begin{enumerate}
\item For odd $p\mid q-\epsilon$, with $\epsilon=\pm1$, take a long root $\alpha$ on whose coroot line
$F$ acts as $\epsilon q$.
\item For $p=2$ and $q$ odd, take long roots $\alpha,\beta$ meeting at angle $120^\circ$. Suppose $F$ acts on
their coroot span as $Qs_\alpha$, with $Q=q$ or $-q$.
\item For $p=5$ and $q\equiv\pm2\pmod5$, take orthogonal long roots $\alpha,\beta$. Suppose $F$ sends $\alpha^\vee$ to
$q\beta^\vee$ and $\beta^\vee$ to $-q\alpha^\vee$.
\end{enumerate}
Let $T_0$ be the torus generated by $\alpha^\vee$ in (1), and by $\alpha^\vee,\beta^\vee$ in (2) and
(3). Then $x\in T_0$. The
roots of $C_{\mathbf G}(x)$ are precisely those perpendicular to the chosen root in (1), or to both chosen
roots in (2) and (3).
\end{lemma}

\begin{proof}
Write $x=v(\theta)$ with $|\theta|=m$. To see that $x$ is rational it suffices to show $(F-1)v\in mY$,
where $Y$ is the cocharacter lattice. A root $\gamma$ centralizes $x$ precisely when
$m\mid\langle\gamma,v\rangle$. For a long
root, pairing with its coroot gives $0,\pm1$ on all roots other than that root and its negative.

In (1), take $v=\alpha^\vee$ and $m=(q-\epsilon)_p$. The pairings with $v$ are $0,\pm1,\pm2$, and $m\ge3$. Thus
the centralizing roots are perpendicular to $\alpha$. The character $\alpha$ extends to the centralizer, takes
its fixed points into $\mu_{q-\epsilon}$, and has value $\theta^2$ at $x$, of order $m$.

In (2), put $m=(q^2-1)_2\ge8$ and $v=Q\alpha^\vee+(Q+1)\beta^\vee$. Then $(F-1)v=(q^2-1)\beta^\vee$. The
reflection formulas $s_\alpha(\alpha^\vee)=-\alpha^\vee$ and
$s_\alpha(\beta^\vee)=\beta^\vee+\alpha^\vee$ give the displayed equality. The three
positive roots of the $A_2$ generated by $\alpha,\beta$ have pairings $Q-1,Q+2,2Q+1$. The first is not
divisible by $m$ because $(Q-1)_2<m$, and the other two are odd. For any other root outside
this $A_2$, put $a=\langle\gamma,\alpha^\vee\rangle$, $b=\langle\gamma,\beta^\vee\rangle$. Both belong
to $\{0,\pm1\}$. If $Qa+(Q+1)b$ is divisible by
$m$, reducing first modulo two gives $a=0$, and then $(Q+1)_2<m$ gives $b=0$. These are exactly
the two orthogonality conditions. In particular the centralizing coroots are perpendicular to $\beta$,
so $\beta$ extends to the centralizer. Its values on the fixed points lie in $\mu_{q^2-1}$ because $F^2$ acts on its
line by $q^2$. Its value $\theta^{Q+2}$ at $x$ has order $m$.

In (3), put $m=(q^2+1)_5$ and $v=\alpha^\vee+q\beta^\vee$. Here $(F-1)v=-(q^2+1)\alpha^\vee$. For the four
roots $\pm\alpha,\pm\beta$ the pairings are $\pm2,\pm2q$. For all other roots they have the form $a+qb$, with
$a,b\in\{0,\pm1\}$. Since $q\equiv\pm2\pmod5$, divisibility by five forces $a=b=0$. The character $\alpha$
extends to the centralizer and takes its fixed points into $\mu_{q^2+1}$, since $F^2$ acts on its line by $-q^2$.
Its value is $\theta^2$ at $x$, of order $m$.
\end{proof}

We record a common check for passage to a central $p$-quotient. Here $Z(\mathbf C)^\circ$ denotes the
identity component of the centre of $\mathbf C$. Use $T_0$ from Lemma~\ref{thm:A.1} and put $\mathbf
C=C_{\mathbf G}(x)$. Every
root of $\mathbf C$ is trivial on $T_0$, so $T_0$ commutes with the torus and root subgroups generating $\mathbf C$.
Thus $T_0\subseteq Z(\mathbf C)^\circ$. The dimension of $Z(\mathbf C)^\circ$ is the torus rank minus the rank of the roots
of $\mathbf C$. If the perpendicular roots have rank $\operatorname{rank}(\mathbf G)-\dim T_0$, equality of dimensions gives
$T_0=Z(\mathbf C)^\circ$. In (1) an element of $T_0\cap Z(\mathbf G)$ is killed by two, since the root evaluates on its
coroot as the square map. In (2) the intersection is killed by three, by the $A_2$ Cartan matrix
$\left(\begin{smallmatrix}2&-1\\-1&2\end{smallmatrix}\right)$. In either case $T_0$ contains no
nontrivial central $p$-element. A conjugator taking $x$
to $xz$ for a central $p$-element $z$ must normalize $C_{\mathbf G}(x)$ and hence $T_0$. Since $x\in T_0$, this forces
$z=1$. Thus centralizers lift in the quotient of $\mathbf G^F$ by a central $p$-subgroup, and the detecting
root character descends because all roots kill the centre.

\section{Blocks of classical groups}\label{sec:B}\label{app:classical}

\begin{proposition}\label{thm:B.1}\label{prop:classical}
Let $S$ be simple of ordinary type $A,{}^2A,B,C,D,{}^2D$, and $J$ a quasisimple cover with $p'$-centre,
$p=2,3,5$. Every positive-defect block of $J$ satisfies $\mathrm{NS}$.
\end{proposition}

\subsection*{A reduction to smaller rank}
We record the reduction used for ordinary groups of Lie type in this section and in Section~\ref{sec:E}. Let $p\nmid q$.

Write $G=\mathbf{G}^F$ with $\mathbf{G}$ simply connected and $Z=Z(G)_p$. For ordinary covers it
suffices to treat $G/Z$: averaging over any further central $p'$-kernel identifies each quotient block
and its local Brauer pairs with their lifts in the trivial central-character summand. The block labels
used here come from the partition of characters into Lusztig series. The semisimple parameter $s$
belongs to the dual group, whose roots and coroots are exchanged. A unipotent block contains a unipotent
character, lying in the series with $s=1$. For a block of $G/Z$ lift to $G$ and let $s$ be its
semisimple $p'$-label in the dual group. Form
\[
 \mathbf{L}^*=C_{\mathbf{G}^*}\bigl(Z(C_{\mathbf{G}^*}(s)^\circ)^\circ\bigr),
 \qquad L=\mathbf{L}^F,\qquad N=N_G(\mathbf{L},e_s^L),
\]
where $\mathbf{L}$ is dual to $\mathbf{L}^*$ and $e_s^L$ is the series idempotent. Here $N$ denotes the
stabilizer of this idempotent in the rational normalizer of $\mathbf{L}$. The displayed $\mathbf{L}^*$
is the smallest Levi containing the connected centralizer. The element $s$ is called \emph{isolated} if
its connected centralizer lies in no proper Levi, and \emph{quasi-isolated} if its full centralizer lies
in no proper Levi. Thus a quasi-isolated parameter which is not isolated still gives a proper
$\mathbf{L}^*$. The full centralizer normalizes it and $N/L$ is an abelian $p'$-quotient of its rational
component group \cite[\S7.A]{BDR17}.

\begin{lemma}\label{thm:B.2}\label{lem:proper-levi}
Suppose $\mathbf{L}^*$ is proper, $N/L$ is cyclic, and the block of $G/Z$ has positive defect. Write the
fixed points of the algebraic derived group of $\mathbf{L}$ as $\prod_i H_i$, with one factor for each
Frobenius orbit of simple components. If every positive-defect block of each $H_i/Z(H_i)_p$ satisfies
(2), then the block of $G/Z$ does as well.
\end{lemma}

\begin{proof}
Let $b$ be the block of $G$ above the given block of $G/Z$. The correspondence of
Bonnaf\'e--Dat--Rouquier associates to $b$ a block $c$ of $N$. We may choose a common defect group $D\le
N$ for $b$ and $c$ so that the correspondence identifies their Brauer pairs on the same subgroups of $D$
\cite[Theorem 7.7]{BDR17}. Cyclicity of $N/L$ supplies the extension hypothesis in this correspondence
\cite[Theorem 2 and Lemma 3]{Ruh20}. Since $N/L$ has order prime to $p$ and $Z$ is a central
$p$-subgroup, $Z\le D\le L$. The blocks of $G/Z$ and $N/Z$ below $b$ and $c$ thus have the same fusion
system on $P=D/Z$ \cite[Proposition 4.7]{Ant}. The block of $N/Z$ covers a block of $L/Z$ with defect
group $P$. A witness for this block of $L/Z$ gives one for the block of $N/Z$ by \cite[Proposition
4.9(i),(v)]{Ant}. Put $M=[\mathbf{L},\mathbf{L}]^F Z/Z$. If $P$ has nontrivial image $A$ in the abelian
quotient $(L/Z)/M$, choose $u\in P$ whose image is nonzero under a homomorphism $A\to C_p$. Conjugation
in $L/Z$ preserves the image in its abelian quotient, so this homomorphism detects every fusion
conjugate of $u$ in $P$. In particular it restricts to a detecting homomorphism on the centralizer of a
fully centralized conjugate. Otherwise $P\le M$ and the same normal-subgroup result reduces to its
covered block. The derived Levi is simply connected; each Frobenius orbit of its simple factors
contributes the fixed points $H_i$ of one factor under the return map. Hence $M=(\prod H_i)/K$ for a
central $p$-subgroup $K$, and each $H_i$ has smaller semisimple rank than $\mathbf{G}$. The central
$p$-subgroup $T=(\prod Z(H_i)_p)/K$ lies in $P$. If $T=P$ the defect group is abelian. Otherwise the
block below it in $M/T=\prod_i H_i/Z(H_i)_p$ has defect group $P/T\ne1$. A block of a direct product is
a tensor product of blocks, with componentwise fusion. Choose a fully centralized witness for a
positive-defect factor and take the identity in the other factors. Its centralizer is the product of the
factor centralizers, so projection to the chosen factor gives the required detection. The
central-quotient and witness-lifting results \cite[Propositions 4.7 and 4.3]{Ant} lift it through $T$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:classical}]
\emph{Maximal defect in defining characteristic.}
Choose an $F$-stable Borel subgroup $\mathbf{B}$ with unipotent radical $\mathbf{U}$. Its fixed point
group $U=\mathbf{U}^F$ is a Sylow subgroup of $G$. Let $\mathbf{V}$ be the subgroup generated by all
nonsimple positive root groups. It is connected and normal in $\mathbf{U}$, and $\mathbf{U}/\mathbf{V}$
is the direct product of the additive groups indexed by the simple roots. There is an $F$-fixed tuple
with every coordinate nonzero. Indeed, on any orbit of simple roots, the return map on the first
coordinate has the form $z\mapsto cz^e$ with $c\ne0$ and $e>1$ a power of the defining characteristic.
The equation $z^{e-1}=c^{-1}$ has a solution over the algebraic closure, and the remaining coordinates
are then determined around the orbit. Lang's theorem for $\mathbf{V}$ lifts this tuple to $u\in U$. The
simple-root coordinates characterize regular unipotent elements in $\mathbf{U}$, and $\mathbf{B}$ is the
unique Borel containing $u$ \cite[Theorem 14.23]{MT}. Consequently, if $gug^{-1}\in U$ then
$g\mathbf{B}g^{-1}=\mathbf{B}$. All such conjugates have nonzero image in the elementary abelian
quotient $(\mathbf{U}/\mathbf{V})^F$. This quotient kills $\Phi(U)$, which contains $\Phi(C_U(v))$ for
every $v\in U$. Thus any fully centralized block conjugate of $u$ satisfies (2). The centre has
$p'$-order, so its quotients have the same Sylow groups and group fusion. This argument also works for
exceptional Steinberg maps: they permute simple-root orbits and preserve nonsimple supports.

\smallskip\noindent
\emph{Maximal defect in cross characteristic.}
At odd $p\nmid q$, Weir's Sylow theorem \cite{Wei55} gives direct products of iterated wreath products
of cyclic $p$-groups for matrix symplectic, orthogonal, linear and unitary groups. Thus (3) and the
cyclic base case give the strict exponent inequality of Lemma~\ref{thm:2.1}. The symplectic and
orthogonal isometry groups have the same Sylow groups, up to isomorphism, as the corresponding simple
groups at odd primes. In type $A$ the determinant and central quotients have $p'$-order if $p\nmid
q-\delta$, where $\delta=1$ for linear groups and $-1$ for unitary groups. Otherwise take
$x=\operatorname{diag}(\zeta,\zeta^{-1},1^{n-2})$ with $|\zeta|=(q-\delta)_p$. In dimension $n\ge4$, the
repeated eigenvalue forces any scalar preserving the multiset to be~$1$. Thus the ordinary centralizer
preserves each of the first two lines. The ratio of its scalar actions on these lines is a character
into a cyclic group of order $q-\delta$. In the unitary case the two lines are chosen nondegenerate for
the standard Hermitian form, so their scalars have norm one. The ratio kills scalar matrices and its
value at $x$ is $\zeta^2$, a generator of the Sylow $p$-subgroup of the target. In dimension three a
nontrivial scalar would make the three eigenvalues one coset of a group of order three. This requires
$p=|\zeta|=3$. In that case $(q-\delta)_3=3$, $(q^2-1)_3=3$, and $(q^3-\delta)_3=9$ by the
lifting-the-exponent formula. Dividing the special group order $q^3(q^2-1)(q^3-\delta)$ by the scalar
centre of order three gives a Sylow subgroup of order nine in the projective group. It is abelian. In
dimension two the odd Sylow group is cyclic.

At $p=2$ and odd $q$, the rank-one projective Sylow group is dihedral (possibly Klein four). In the
nonabelian case its commutator subgroup is generated by the square of a rotation, so Lemma~\ref{thm:2.1}
applies. In linear or unitary dimension $n\ge3$ use the two-root construction above on the first three
coordinates, with $Q=\delta q$. A torus with the required twist exists: in the unitary case the longest
Weyl element composed with the diagram automorphism acts as $-1$. The eigenvalues of $x$ are $\theta^Q$,
$\theta$, $\theta^{-(Q+1)}$, $1^{n-3}$. A scalar preserving them has 2-power order, being a ratio of
eigenvalues. A nontrivial group of such scalars would contain $-1$. The two eigenvalues of order $m$
must then be swapped, so $v_2(Q-1)=v_2(m)-1$. This forces $v_2(Q+1)=1$, leaving the unique eigenvalue of
order $m/2\ge4$ without a partner. Thus the projective centralizer lifts to the ordinary one; the root
character $\beta$ kills scalars and still detects $x$.

In symplectic dimension at least four take $r$ of order $t=(q-\epsilon)_2\ge4$ on a plane with rotation
torus of order $q-\epsilon$, and extend it by the identity. Its projective centralizer lifts since $1$
occurs and $-1$ does not. Projection to the plane torus modulo $\{\pm1\}$ detects $r$. In orthogonal
dimension at least seven choose two planes of signs $\epsilon,-\epsilon$, with nondegenerate complement,
and take $x=(r,-I_2,I)$. Choose $\epsilon$ so that $4\mid q-\epsilon$. The spinor norm on the rotation
group of a plane of sign $\eta$ is the quotient of its cyclic group of order $q-\eta$ by the squares.
This follows from the degree-two spin covering of that torus. The rotation $r$ generates the Sylow
2-subgroup on the first plane, so it is a nonsquare. On the second plane $(q+\epsilon)_2=2$, so $-I_2$
is also a nonsquare. Thus $x\in\Omega$. The $1,-1$ multiplicities differ, so its projective centralizer
again lifts. Its restriction to the first plane is a rotation, since reflections invert $r$. The same
projection detects $x$. The lower-rank identifications are $B_2=C_2$, $D_3=A_3$ and $B_1=C_1=A_1$.

\smallskip\noindent
\emph{Blocks below maximal defect.}
We induct on the semisimple rank, with the small fixed-point groups treated in Section~\ref{sec:D}. For
an ordinary classical group the factors $H_i$ in Lemma~\ref{lem:proper-levi} again have ordinary
classical type. Indeed a classical Levi preserves the weight spaces of its defining torus in the natural
module. Frobenius permutes the spaces and can replace a linear factor by its dual; on an orthogonal
factor it preserves the natural representation. In particular the return map on a $D_4$ factor cannot be
triality, which interchanges the natural and half-spin representations.

Humphreys' theorem \cite{Hum71} gives full or zero defect in defining characteristic. Assume $p\nmid q$.
In type $A$ the connected centralizer of $s\ne1$ is the proper eigenspace Levi of a projective matrix.
Its component group embeds in the cyclic group of scalars taking a lift to a conjugate. Use the rank
reduction. For $s=1$, at two all unipotent characters of a classical group belong to its principal block
\cite[Theorem 21.14]{CE04}. At odd $p$, unipotent characters of the special group are restrictions of
unipotent characters of the corresponding general group. If $p\nmid q-\delta$, the determinant index is
prime to $p$ and a covering block has the same defect, a product of the wreath groups above
\cite[(7A)]{FS82}. If $p\mid q-\delta$ every partition has empty 1-core, so the same classification
places all general-group unipotent characters in the principal block; its unique covered block is
principal.

In types $B,C,D,{}^2D$ first take $p=2$, so $q$ is odd. A nonidentity label $s$ of odd order has an
odd-order geometric lift to a symplectic or special orthogonal matrix. Some eigenvalue $\lambda$ differs
from $\pm1$. The pair $\lambda,\lambda^{-1}$ contributes a general linear factor to the connected
centralizer, whose scalar torus remains positive dimensional under the central isogeny. Thus the
connected centralizer lies in a proper Levi. Its component group embeds in the centre of the simply
connected dual cover, a 2-group, and has exponent dividing $|s|$ by Bonnaf\'e's component-group theorem
\cite[\S7.A]{BDR17}. Hence $N=L$ and the rank reduction applies. For $s=1$ use the principal block as
above.

\smallskip\noindent
\emph{Odd cross characteristic in the other classical types.}
For odd $p\nmid q$ in types $B,C,D,{}^2D$ the following argument applies to every block of every
ordinary cover, including faithful spin blocks. Choose $x\in C_J(D)$ whose coefficient in the block
idempotent $b$ is nonzero. Such an element exists since $\operatorname{Br}_D(b)\ne0$. If a Sylow
$p$-subgroup $P$ of $C_J(x)$ contains $D$, the coefficient of $x$ survives in $\operatorname{Br}_P(b)$
as well. Maximality of $D$ gives $P=D$.

For the ordinary quasisimple covers in these types we can compute the isomorphism type of $D$ in a full
symplectic or orthogonal isometry group $I$. Indeed, the simply connected group maps onto $J$ with
central 2-group kernel and maps onto $\operatorname{Sp}(V)$ or $\Omega(V)$ with central 2-group kernel.
Here $\Omega(V)$ is the image of the spin group in the orthogonal group $O(V)$. If $\pi:H\to H/K$ is
either quotient and $y\in H$, then the homomorphism
\[
  \pi^{-1}(C_{H/K}(\pi y))\longrightarrow K,\qquad
  h\longmapsto hyh^{-1}y^{-1},
\]
has kernel $C_H(y)$. Its image and $K$ are 2-groups, so the centralizers of $y$ and $\pi y$ have
isomorphic Sylow $p$-subgroups. Also $[O(V):\Omega(V)]$ is a power of two. In even defining
characteristic we use $B_n(q)\cong C_n(q)$. Hence, for an appropriate matrix $y\in I$, the group $D$ is
isomorphic to a Sylow $p$-subgroup of $C_I(y)$.

Write $y=su$ for its commuting semisimple and unipotent parts. The semisimple centralizer decomposes as
a direct product of isometry groups on the primary spaces for the eigenvalues $1,-1$, general linear
groups on pairs of reciprocal primary spaces, and unitary groups on self-reciprocal primary spaces over
extension fields. The centralizer of $y$ is the product of the centralizers of the components of $u$ in
these factors. In each factor the unipotent centralizer modulo a normal subgroup of order a power of the
defining characteristic is a direct product of general linear, unitary, symplectic or orthogonal groups,
with a possible extra elementary abelian 2-factor in characteristic two. These assertions follow from
\cite[Chapters 2 and 4--7]{DLO}. More precisely, the structure formulas in the preprint version are
Theorems 2.2.8, 4.1.2--4.1.4, 5.2.1, 6.1.2 and 7.1.1. In even characteristic Theorem 5.2.1 for $O(V)$
assumes that its unipotent argument lies in $\Omega$. This holds on the 1-primary space: $y\in\Omega(V)$
has $\operatorname{rank}(y-1)$ even by the Dickson invariant, and $y-1$ is invertible on the
complementary even-dimensional space (its eigenvalues occur in inverse pairs). The restriction of $y$ to
the 1-primary space is unipotent.

Passing through the indicated normal subgroups preserves Sylow $p$-subgroups up to isomorphism, as does
discarding each 2-factor. Weir's theorem \cite{Wei55} now expresses $D$ as a product of iterated wreath
products of cyclic $p$-groups. By (3) and the cyclic base case, $\exp(D')<\exp(D)$ for $D\ne1$, so
Lemma~\ref{thm:2.1} gives the required witness.

\smallskip\noindent
\emph{Base cases and exceptional covers.}
The small rational factors $\mathrm{SL}_2(2)$, $\mathrm{SL}_2(3)$, $\mathrm{SU}_3(2)$,
$\mathrm{Sp}_4(2)$ occurring in the induction have abelian cross-characteristic Sylow subgroups after
the indicated central $p$-quotient (orders 1, 3, 4, 5 or 9). For an exceptional Schur cover $J$ with
$p'$-centre, the map to its simple quotient induces an isomorphism between Sylow $p$-subgroups and
preserves conjugacy of their elements, by the unique lifting of $p$-elements explained in
Section~\ref{sec:A}. In the maximal-defect case use the preceding maximal-defect arguments for the
principal block of the simple quotient. Its fusion system consists of all group conjugations between
subgroups of a Sylow subgroup. A fully centralized witness there remains fully centralized for the
fusion of any block of $J$ with that Sylow subgroup as defect group: the latter conjugacy class is a
subset and contains the witness. For these covers \cite[proof of Proposition 8.2]{KM13} gives maximal
defect, all characters of height zero, or $3.\Omega_7(3)$ at two with defect order at most eight. The
second case has abelian defect \cite[Theorem A]{MNSFT24}; the nonabelian groups of order eight have
derived exponent two. This finishes the induction and proves the proposition.
\end{proof}

\section{Maximal defect in simple groups}\label{sec:C}

Write
\[
\mathcal X_3=\{\mathrm{Ru},J_4,{}^2F_4(2)'\}\cup
\{{}^2F_4(2^f):f>1\text{ odd},\ 3\nmid f\},
\qquad \mathcal X_5=\{\mathrm{Th}\},
\]
and set $\mathcal X_p=\varnothing$ otherwise.

\begin{theorem}\label{thm:C.1}
If $S$ is nonabelian simple, $p\mid |S|$ and $S\notin\mathcal X_p$, then some $p$-element of $S$ is
detected in its centralizer.
\end{theorem}

\begin{proof}
Fix a Sylow $p$-subgroup $P$ of $S$. In any $S$-conjugacy class of $p$-elements we may choose
$x\in P$ such that $C_P(x)$ is a Sylow $p$-subgroup of $C_S(x)$. Indeed, a Sylow subgroup of $C_S(x)$
contains its central $p$-element $x$ and is conjugate into $P$. For such a choice, any homomorphism
$f\colon C_P(x)\to\mathbb F_p$ with $f(x)\ne0$ gives a detecting map on $C_S(x)$. Compose transfer to the
abelianization of $C_P(x)$ with $f$. Since $x$ is central in $C_S(x)$, its image is $[C_S(x):C_P(x)]f(x)$,
which is nonzero. Conversely, a detecting map on $C_S(x)$ restricts to one on $C_P(x)$. In particular
an abelian $P\ne1$ suffices: take $x\in P\setminus P^p$.

For $p>5$ use \cite[Theorem 5.1]{ABR}. In $A_n$ an odd $p$-cycle is detected by restriction to its
support, since permutations commuting with it act on that support by powers of the cycle. For
$p=2$ take $(1234)(56)$ and restrict to its unique four-cycle support when $n\ge6$. The Sylow
$2$-subgroups of $A_5$ are abelian. For the classical groups and for groups in defining characteristic
apply the maximal-defect argument of Section~\ref{sec:B} to the principal block. Full centralization in its
fusion system is exactly the Sylow-centralizer condition of the first paragraph of this proof, so
transfer gives the required homomorphism on the group centralizer. The sporadic groups outside
the stated exceptions are covered by \cite[Proposition 5.5]{ABR}. In the Tits group an element of
class $16A$ generates its own centralizer, giving detection at two \cite{Atlas}. Its Sylow groups at five
and thirteen are abelian. The Suzuki and small Ree groups have abelian cross-characteristic
Sylow subgroups \cite[proof of Theorem 5.1]{ABR}.

In $S={}^2F_4(q)$, $q=2^f>2$ with $f$ odd, the Sylow $5$-subgroups are abelian by the torus
calculation in \cite[proof of Lemma 15]{RZ24}. For $p=3$ outside $\mathcal X_3$ we have $a=v_3(q+1)=
1+v_3(f)\ge2$. There is an element of order three with centralizer $\mathrm{SU}_3(q)$ \cite[Lemma 13]{RZ24}.
Use a unitary basis over $\mathbb F_{q^2}$ for the standard hermitian form. The diagonal entries of norm one
form a cyclic group of order $q+1$. Thus the determinant-one diagonal $3$-group $T\cong C_{3^a}^2$ and a
coordinate cycle $s$ form a Sylow subgroup $P$ of $S$ since $|S|_3=3^{2a+1}$. For $t=\operatorname{diag}(a,b,c)\in T$
and $i=1,2$, the cube of $ts^i$ is $abc$ times the identity, hence is $1$. Every element of order $3^a$
therefore lies in $T$, and is nonscalar since a determinant-one scalar has order at most three. A
nontrivial coordinate cycle fixes only scalar diagonal matrices. Consequently the centralizer in
$P$ of every element of order $3^a$ is $T$. Such an element lies outside $T^3$ by its order. This applies
also to the representative chosen in the first paragraph and gives detection.

For the other exceptional types, first suppose $p$ is odd and $p\mid q-\epsilon$ for $\epsilon=\pm1$. The highest
long root $\alpha$ is fixed by the defining diagram automorphism. Twisting the standard torus by $1$ or
$s_\alpha$ gives action $\epsilon q$ on its line, so Lemma~\ref{thm:A.1}(1) applies. Only $E_6$ at three
can require a central
$p$-quotient. The roots perpendicular to the highest root contain the $A_5$ on nodes $1,3,4,5,6$ in
Bourbaki numbering. The quotient check after the lemma applies.

This settles all cases at three. At five with $q\equiv\pm2\pmod5$, the Sylow groups in $G_2,{}^3D_4,F_4$
are abelian by \cite[Lemma 5.3]{ABR}. For $E_6,{}^2E_6$ and $E_7$ the Sylow $5$-subgroups are abelian
whenever $q$ has order four modulo five \cite[proof of Proposition 7.6]{FMZ}. It remains to treat $E_8$.
Choose a standard subsystem $D_4$ in $E_8$ and use its usual coordinates, in which the roots are
$\pm e_i\pm e_j$. In this subsystem put $\alpha=e_1-e_2$, $\beta=e_1+e_2$. The signed permutation $e_1\mapsto e_2$,
$e_2\mapsto-e_1$, $e_3\mapsto-e_3$, $e_4\mapsto e_4$ belongs to $W(D_4)$ and sends
$\alpha\mapsto\beta\mapsto-\alpha$. Its torus realizes
Lemma~\ref{thm:A.1}(3). All relevant centres have order prime to five.

At two, each remaining root system has a pair of long roots $\alpha,\beta$ meeting at $120^\circ$ and fixed
by the diagram automorphism. In $G_2$ take simple roots of the long-root $A_2$. In type ${}^3D_4$
take $\alpha_2$ and $\alpha_1+\alpha_2+\alpha_3+\alpha_4=s_1s_3s_4(\alpha_2)$. In
$F_4,E_6,{}^2E_6,E_7,E_8$ take the Bourbaki pairs
$(1,2),(1,3),(2,4),(1,3),(8,7)$, respectively. The order-three diagram automorphism fixes the
two displayed triality roots, and the order-two diagram automorphism of $E_6$ fixes nodes $2$ and
$4$. Hence twisting by $s_\alpha$ gives Lemma~\ref{thm:A.1}(2), with $Q=q$. For the central involution in $E_7$ use
the quotient check after the lemma. In fact the roots perpendicular to $\alpha_1,\alpha_3$ include the four
simple roots on nodes $2,5,6,7$ and the highest root of the $E_6$ on nodes $1,\dots,6$. Its coefficients
in that system are $(1,2,2,3,2,1)$, so these five perpendicular roots are independent.
\end{proof}

\section{Quasisimple blocks and the remaining finite families}\label{sec:D}

\begin{theorem}\label{thm:D.1}\label{thm:quasisimple}
Let $L$ be quasisimple with centre of order prime to $p$ and let $D$ be a nontrivial
defect group of a block of $kL$. If the block fails $\mathrm{NS}$, then $|D|\le p^3$.
For an ordinary group of Lie type, or one of its central quotients, the stronger
assertion holds that a failure requires maximal defect and $L/Z(L)\in\mathcal X_p$.
\end{theorem}

Here an ordinary group of Lie type is the fixed-point group of the simply connected simple
algebraic group under a Steinberg endomorphism. The stronger assertion for these groups is
needed when a proper Levi subgroup occurs. We give the finite-family cases here and complete
the induction in Section~\ref{sec:E}.

Write $S=L/Z(L)$. In maximal defect, any $p$-element of $S$ detected in its centralizer can be
conjugated into the image of $D$. Its coset has a unique $p$-element lift, since the kernel is central
of $p'$-order. Pull back the detecting map to the centralizer of that lift and restrict it after fusion
to a fully centralized representative in $D$. Theorem~\ref{thm:C.1} therefore handles $S\notin\mathcal X_p$.
Every group on the list has Sylow $p$-subgroups of order $p^3$. For the sporadic groups and the Tits group see
\cite{Atlas}. For $S={}^2F_4(q)$ use $|S|_3=3(q+1)_3^2$ and $(q+1)_3=3$.

Assume henceforth that the defect is nonmaximal and that $p\in\{2,3,5\}$, using \cite[Theorem~1.6]{Ant}
for larger primes. All simples in the block have the same character of $Z(L)$: the
primitive idempotents of $kZ(L)$ are central in $kL$, and exactly one acts as the identity on
the block. Let $K$ be the kernel of that character. Multiplication by the central idempotent
$e_K=|K|^{-1}\sum_{z\in K}z$ gives the algebra isomorphism $k[L/K]\to kLe_K$, $gK\mapsto ge_K$.
It identifies the local Brauer maps because an element centralizing a $p$-subgroup modulo $K$ centralizes
each element of the subgroup: each coset of $K$ contains at most one $p$-element. Moreover
$Z(L/K)=Z(L)/K$, since $L/Z(L)$ is nonabelian simple. We can therefore assume the central
character is faithful and the centre is cyclic. Section~\ref{sec:B} treats the ordinary classical groups. The
exceptional Lie types are completed in Section~\ref{sec:E}.

\smallskip\noindent
Alternating groups. At odd $p$, a positive-defect group of $A_n$ or $2.A_n$ is a Sylow subgroup of $S_{pw}$
up to isomorphism, where $w$ is the block weight \cite{Ols,Cab}. This description applies to the spin
blocks as well. The alternating subgroup has index two in the corresponding symmetric group
or double cover, which leaves the odd defect group unchanged. Writing $pw$ in base $p$ describes
a Sylow $p$-subgroup of $S_{pw}$ as a product of iterated wreath products of $C_p$: split the support
into sets of sizes $p^t$, with multiplicities given by the digits. On $p^t$ letters a Sylow subgroup is
obtained from the one on $p^{t-1}$ letters by wreathing with $C_p$. These subgroups have the required
orders by the formula $v_p(n!)=\sum_{j\geq 1}\lfloor n/p^j\rfloor$. Now (3) and Lemma~\ref{thm:2.1} apply.

At $2$, the defect group of $A_n$ is Sylow in $A_{2w}$. For $w\leq 2$ it is abelian. For $w\geq 3$ choose it
to contain $x=(1234)(56)$. Every element of $C_{A_n}(x)$ preserves the unique four-cycle support;
restriction gives a homomorphism to $\langle(1234)\rangle$ taking $x$ to a generator. The additional covers of
$A_6,A_7$ of central order divisible by $3$ can occur at $2$ and $5$. Their Sylow orders at these primes
are $8$ and $5$ respectively. A nonabelian group of order eight has exponent four and commutator
subgroup of order two.

\smallskip\noindent
Sporadic groups. The two tables of An and Eaton give the following bounds for noncyclic,
nonmaximal defect; cyclic defect already satisfies Lemma~\ref{thm:2.1}. The bounds are taken from
\cite[Table~1]{AE11} and \cite[Table~1]{AE13}. The bounds include faithful blocks of covering groups.
\[
\begin{array}{c|c|l}
 p & |D|\text{ at most} & \text{exceptions to this bound} \\
 \hline
 5 & 25 & \text{none} \\
 3 & 9 & \mathrm{Co}_1,\mathrm M\quad (|D|=27) \\
 2 & 16 & \mathrm{Ly}\quad (|D|=128)
\end{array}
\]
For odd $p$ every order is at most $p^3$, including the two exceptional orders in the middle row. In
the exceptional nonmaximal $3$-blocks of the simple groups $\mathrm{Co}_1$ and $\mathrm M$, the defect groups meet
classes $3\mathrm{D}$ and $3\mathrm{C}$, respectively. Their centralizers are $C_3\times A_9$ and
$C_3\times\mathrm{Th}$ \cite[proof of Theorem~3.16]{ARW}.
The class element generates the centre, so projection to the first factor detects
it in either case. At $p=2$, a nonabelian group $D$ of order at most $16$ has $|\Phi(D)|\leq4$. In
particular its Frattini subgroup is abelian and Lemma~\ref{thm:2.1} applies.

The proof of \cite[Theorem~3.16]{ARW} shows directly that the defect group of the indicated
$2$-block of $\mathrm{Ly}$ contains an element of class $8\mathrm{A}$ detected in its centralizer. This is the stronger
local assertion needed here.

\smallskip\noindent
Lie type and the Tits group. In defining characteristic, Humphreys' theorem \cite{Hum71} gives only
zero or maximal defect in the ordinary simply connected group, and the same holds in central
$p'$-quotients. For exceptional covering groups, the character-table check in \cite[proof of Proposition~8.2]{KM13}
gives height zero for every character of a nonmaximal block, except possibly at $p=2$ in
$3.\Omega_7(3)$ with $|D|\leq8$. The height-zero theorem \cite{MNSFT24} gives abelian defect in the first case;
the order-eight argument applies in the second. The Tits group has trivial Schur multiplier and
order $2^{11}3^35^2 13$. Its nonmaximal positive defects at odd primes are abelian. Its $2$-blocks have
defects $11,0,0$, by the modular character table of the Tits group. The same multiplicities can
be read from \cite{Bre} with \verb|Collected(PrimeBlocks(CharacterTable("2F4(2)'"),2).defect)|.

\smallskip\noindent
Small groups in Levi subgroups. The rank induction can involve groups below the simplicity
range. At a nondefining $p\leq5$, the following table lists all their nontrivial Sylow groups after
quotienting by the central $p$-part.
\[
\begin{array}{c|c}
\text{group} & (p,\text{ Sylow group}) \\
\hline
\mathrm{SL}_2(2) & (3,C_3)\\
\mathrm{SL}_2(3) & (2,C_2^2)\\
\mathrm{SU}_3(2) & (3,C_3^2)\\
\mathrm{Sp}_4(2)=S_6 & (3,C_3^2),\ (5,C_5)\\
{}^2B_2(2) & (5,C_5)\\
{}^2G_2(3) & (2,C_2^3)
\end{array}
\]
For $\mathrm{SU}_3(2)$ the diagonal third roots of determinant one and a three-cycle generate a subgroup
of order $27$, whose quotient by the scalars is $C_3^2$. The small Ree group has $\mathrm{PSL}_2(8)$ normal of
index three, whose Sylow $2$-subgroup is the additive group of $\mathbb F_8$. The other entries follow from
the natural actions (the Suzuki group has order $20$).

In $G_2(2)$ the only relevant prime is $3$ and the Sylow order is $27$. Proper defects are abelian.
For maximal defect choose a witness $x$ for the normal subgroup $N=\mathrm{PSU}_3(3)$ of index two
by Theorem~\ref{thm:C.1}. Transfer from $C_{G_2(2)}(x)$ to $C_N(x)$ followed by the detecting map sends $x$
to $[C_{G_2(2)}(x):C_N(x)]$ times its nonzero value, so still detects it. Finally, $F_4$ is not a proper
connected Dynkin subdiagram of any irreducible Dynkin diagram, so $ {}^2F_4(2)$ does not occur as
a derived component in a proper Levi. This completes the finite cases of Theorem~\ref{thm:D.1}.

\section{Unipotent and isolated blocks in exceptional Lie type}\label{sec:E}

Let $G=\mathbf{G}^F$ be of ordinary simply connected exceptional type, including triality and the
Suzuki--Ree families. Let $p\in\{2,3,5\}$ be different from the defining characteristic, and put
$Z=Z(G)_p$. We prove that every positive, nonmaximal-defect unipotent or isolated block of
$G/Z$ satisfies $\mathrm{NS}$. A block inflated across a further central $p'$-quotient has the same Brauer
pairs and fusion, via the central idempotent averaging over the kernel. The exceptional Schur
covers and the small derived groups were treated in Section~\ref{sec:D}.

For the ordinary split and graph-twisted groups we use the following part of the block
parametrization. For an odd prime $p$ let $e$ be the multiplicative order of $q$ modulo $p$. At $p=2$
use the order of $q$ modulo four. A $\Phi_e$-torus is a rational torus on whose cocharacter space the
eigenvalues of $F/q$ are primitive $e$th roots of unity. For $e=1,2$ this means that $F$ acts by
$q,-q$, respectively. An $e$-split Levi is the centralizer of such a torus. The classification labels
the blocks under consideration by pairs $(\mathbf{L},\lambda)$ consisting of an $e$-split Levi and an irreducible
character of $\mathbf{L}^F$. We need the derived type of $\mathbf{L}$ and the position of its central torus in a defect
group. The character $\lambda$ serves to distinguish labels on the same Levi.

We use the numbered block labels of \cite{KM13}, including its supplement. The corrected
allocation of unnumbered Harish--Chandra series in \cite[Proposition~6.9]{KM25} leaves the numbered
labels used below unchanged. For a labeling pair $(\mathbf{L},\lambda)$ a defect group contains $Z^\circ(\mathbf{L})^F_p$, by
\cite[Theorems~1.2(b) and~7.12(d)]{KM13} for bad primes. For good-prime labels see \cite[proof of
Theorem~1.2]{Hol}, and for unipotent blocks see \cite[Theorem~A]{Eng00}. An element $x$ in a defect group
detected by a homomorphism $C_G(x)\to C_p$ gives a fusion witness. To see this, transport the
homomorphism to a fully centralized block-fusion conjugate of $x$, then restrict to its centralizer
in the defect group.

The Suzuki and small Ree groups have abelian cross-characteristic Sylow subgroups. At $p=3$
in cross characteristic, the principal block is the only block of $G_2$, $ {}^3D_4$ or $ {}^2F_4$ with nonabelian
defect \cite[proof of Proposition~4.1]{BrM}. Their Sylow $5$-subgroups and those of $F_4$ are abelian,
since $5$ does not divide the Weyl-group order. In triality at $2$, the only quasi-isolated odd-order
parameter is $1$ and the only unipotent block is principal \cite[Section~5]{EKKS14}. The large Ree
group has defining characteristic two. We include $G_2$ at two in the table below.

\subsection*{Odd primes}
In the notation $E_6^\delta(q)$, the signs $\delta=+1$ and $-1$ denote $E_6(q)$ and $ {}^2E_6(q)$
respectively. Independently, when $p\mid q-\epsilon$ for $\epsilon=\pm1$, put $p^a=(q-\epsilon)_p$. The construction for
the rows of the table below is as follows. We will find a rational maximal torus $\mathbf{T}\subseteq\mathbf{L}$ and a
long root $\alpha$ perpendicular to the roots of $[\mathbf{L},\mathbf{L}]$, with $F$ acting as $\epsilon
q$ on its coroot line. For
$|\zeta|=p^a$, the element $x=\alpha^\vee(\zeta)$ belongs to $Z^\circ(\mathbf{L})^F_p$. Indeed the
coroot torus commutes with $\mathbf{T}$
and with every root subgroup of $\mathbf{L}$, so its connected image lies in the centre of $\mathbf{L}$. The relation
$\zeta^{\epsilon q}=\zeta$ gives rationality. Thus $x$ lies in a defect group, and Lemma~\ref{thm:A.1}(1) detects it.

The following list gives the nonabelian cases to which we apply this test. In the middle
column the numbers are the nonunipotent rows of \cite[Tables~2--7 and Supplement, Table~1]{KM13}.
The same rows apply after Ennola duality. A $1$ in the last column means a torus.
\[
\begin{array}{cll}
(G,p)&\text{rows}&\text{possible derived types of }\mathbf{L}\\
\hline
(F_4,3)&3,5,7&1\\
(E_6^\delta,3)&13,14&1\\
(E_7,3)&3,5,6,8,9,10,12,14,15,17,19,20&1,A_1,A_1^2,A_1^3,D_4\\
(E_8,3)&1,2,3,4,6,7,8,9,10,12&1,A_1^2,A_1^3,D_4\\
(E_8,5)&1,3,7,10,13,16,45&1
\end{array}
\]
The abelian exceptions are identified in \cite[Propositions~3.5, 4.3, 5.3, 6.7 and~6.10]{KM13}. In
particular all relative Weyl groups in its Table~8 and in Supplement, Table~2 have order prime to
five. Theorem~1 of the supplement identifies row~45 and its Ennola dual as its only nonabelian
cases. Ennola duality replaces $q$ by $-q$ in the torus and Levi data. Proposition~6.11 extends
the conclusions for $E_8(q)$ to $q=2$. In particular the exceptional cases to check there at $p=3$
are the Ennola duals of rows~12--17 of Table~6, of which only row~12 has nonabelian defect,
with a torus as its Levi. At $p=5$ the applicable rows of Table~8 have abelian defect. Among
nonprincipal unipotent blocks of nonabelian defect at odd bad primes the only cases are the
$D_4$ labels of $E_6^\epsilon,E_7,E_8$ at three \cite[Lemma~7.3 and Table~5]{FLLMZ}. The $E_7$ and $E_8$ labels are
covered by the $D_4$ argument below. We treat the central quotient in $E_6$ separately.

At the good prime five in $E_6^\delta,E_7$, \cite[proofs of Propositions~7.6--7.7 and Tables~2--3]{FMZ} give
$q\equiv\epsilon\pmod{5}$ in every nonabelian case. The only unipotent one is principal. The nonunipotent
labels have a full $e$-torus as Levi. The dual centralizer types at $e=1$ are $A_5A_1$ in $E_6$, and
$A_5A_2$, $D_6A_1$, $A_7.2$, $\Phi_1.E_6.2$ in $E_7$, with their Ennola duals at $e=2$. For the torus labels see
also \cite[Remark~3.3 and Theorem~1.2]{Hol}. At $e=1$ the relevant Levi entries are those of
\cite[Table~3, row~13, and Table~4, rows~1, 3, 5 and~8]{KM13}. The same pairs apply at the good prime by
the cited remark. Here $e=1$ for $\epsilon=1$ and $e=2$ otherwise. The $E_6$ case on this list is split for
$e=1$ and twisted for $e=2$. To check the other signs directly, put $Q=\delta q\equiv-1\pmod{5}$. In
the order formula for $E_6^\delta(q)$, only the even degrees among $2,5,6,8,9,12$ contribute a factor of
five. Each contributes $(Q+1)_5$, since none of those even degrees is divisible by five. For the
rational torus with Frobenius $\epsilon q\tau$ described below, the diagram involution $\tau$ has eigenspace
dimensions four and two for $+1$ and $-1$. The order of its group of fixed points, $|\det(F-1)|$, is
$(q-\epsilon)^4(q+\epsilon)^2$. In the present case $\delta=-\epsilon$, so its $5$-part is $(Q+1)_5^4$,
the full $5$-part of the group
order. This torus therefore contains a Sylow $5$-subgroup. All defect groups are then abelian.

For the torus choice, write the given $e$-split Levi as $\mathbf{L}=C_{\mathbf{G}}(\mathbf{S})$ for a
$\Phi_e$-torus $\mathbf{S}$. The
Sylow-torus theorem \cite[Theorem~3.4]{BM} puts $\mathbf{S}$ in a Sylow $\Phi_e$-torus, and all such Sylow tori
are conjugate by $G$. In $F_4,E_7,E_8$ the Weyl group contains $-1$, so a torus with scalar Frobenius
$\epsilon q$ exists and has full absolute rank. The extending Sylow torus is therefore a maximal torus $\mathbf{T}$
with this same action. It centralizes $\mathbf{S}$, which puts it inside the given $\mathbf{L}$. In $E_7$ or $E_8$, any three
mutually orthogonal roots have a perpendicular root. Indeed the subsystem perpendicular to
one root is $D_6$ in $E_7$, or $E_7$ in $E_8$ (the usual coordinate realizations). In $D_6$, perpendicular to
$e_1-e_2$ is $A_1+D_4$, so any further root in this subsystem is perpendicular to a root of its other
factor. In $E_8$, the roots perpendicular to the first root form $E_7$, and those perpendicular to the
first two form $D_6$. The subsystem perpendicular to the third root in this $D_6$ contains $D_4$. For
a set of just one or two roots the same computations give a perpendicular root at an earlier
step. For a standard $D_4$ Levi the simple roots are $2,3,4,5$ in Bourbaki numbering, and root~$7$
is perpendicular to all four. Weyl conjugacy gives the assertion for any such Levi. For $E_6^\delta$ write
$\tau$ for the diagram involution. The longest Weyl element acts as $-\tau$. When $\delta=\epsilon$ the defining
Frobenius is split for $e=1$ or is the graph twist for $e=2$. In the latter case composing the
graph automorphism with the longest Weyl element gives $-1$. Thus in both cases there is a
torus with scalar Frobenius $\epsilon q$. In the unaligned row~14 at three, Table~3 (and its Ennola dual)
gives $\mathbf{L}$ itself as a maximal torus with a four-dimensional $\Phi_e$-part. On the standard torus with
Frobenius $\epsilon q\tau$, the $\tau$-fixed space also has dimension four, the full $\Phi_e$-rank by the order formula.
Its centralizer is this torus because a perpendicular root would satisfy $\tau(\gamma)=-\gamma$, impossible
since $\tau$ preserves positive roots. Sylow-torus conjugacy therefore identifies the specified $\mathbf{L}$ with
this standard torus over the finite field. The diagram involution fixes the simple root numbered
$2$, providing the required coroot line.

For the central quotient in $E_6$ at three, all roots are conjugate to the highest root. Its
perpendicular roots have rank five, as noted in the proof of Theorem~\ref{thm:C.1}. The central-quotient
argument following Lemma~\ref{thm:A.1} therefore applies.

For the unipotent $3$-block with $D_4$ Levi in $E_6^\epsilon$, the calculation in \cite[Lemma~7.3 and
Table~5]{FLLMZ} gives a defect group $P$ with an abelian normal subgroup $A\cong C_{3^a}^2$ of index three and
$|Z(P)|=3$. The ambient central subgroup $Z=Z(G)_3$ also has order three and lies in $P$, so
$Z=Z(P)$. Choose $g$ lifting a generator of $P/A$, and write $w$ for its action on $A$, in additive
notation. Since $A$ is abelian, $w^3=1$ and $P'=(w-1)A$. The group $V=3^{a-1}A$ is a two-dimensional
$\mathbb{F}_3$-space. On $V$ the endomorphism $w-1$ is nilpotent because $(w-1)^3=w^3-1=0$.
In dimension two its square is therefore zero. Consequently
\[
  3^{a-1}P'=(w-1)V\subseteq V^w\subseteq Z(P)=Z.
\]
Also $V^w\ne0$, so $Z\subset A$. Since $|V|=9>|Z|$, the quotient $A/Z$ still has exponent $3^a$. Thus
$\exp((P/Z)')\le3^{a-1}<\exp(P/Z)$, and Lemma~\ref{thm:2.1} applies.

\subsection*{The prime two}
Choose $\epsilon=\pm1$ with $q\equiv\epsilon\pmod{4}$ and put $m=(q-\epsilon)_2$. Thus $m\ge4$. The
nonprincipal unipotent blocks of nonabelian defect occur only in $E_7$ and $E_8$. Their defect groups
have, respectively, normal $C_m$ with quotient $C_2$, and normal $C_m^2$ with quotient $C_2^2$ \cite[Table~10]{KM25}.
In the nonunipotent isolated series the only blocks below the first numbered row of
an individual series are $E_8$ rows~4 and~6. Their defect groups contain, respectively, $C_m^2$ and
$C_{2m}$ of index two \cite[proof of Proposition~6.4]{KM13}. For completeness, the exhaustiveness of
these two nonunipotent exceptions, together with the unipotent ones of noncentral defect, is
stated in \cite[Lemma~7.1, arXiv version]{Ruh}. In every case there is an abelian normal subgroup
$A$ with elementary abelian quotient. This property passes to any quotient by taking the image
of $A$. For each resulting nontrivial defect group $D$ the Frattini subgroup lies in the image of $A$,
since an elementary abelian quotient kills all squares and commutators. Hence $\Phi(D)$ is abelian,
and Lemma~\ref{thm:2.1} gives the assertion.

It remains to treat the first rows. In these rows the defect group is $G$-conjugate to a Sylow
$2$-subgroup of $H=\mathbf{H}^F$, where $\mathbf{H}=\pi^{-1}(C_{\mathbf{G}^*}(s))$ and
$\pi:\mathbf{G}\to\mathbf{G}_{\mathrm{ad}}\cong\mathbf{G}^*$. This is Ruhstorfer's
Proposition~E(a), with the construction in Section~2.2 of \cite{Ruh}. Its hypothesis is maximal defect
within the $s$-series, namely $|D|=|C_{\mathbf{G}^*}(s)^F|_2$ for the block upstairs in $G$. The required equality
follows from the maximal-block list of \cite[Proposition~E and Lemma~7.1, arXiv version]{Ruh}. The
defect group orders are also given by \cite[Theorem~1.2]{KM13}. The component group of $\mathbf{H}$ has
odd order. Consequently taking fixed points of $\mathbf{H}^\circ$ gives the same Sylow $2$-subgroups as taking
fixed points of $\mathbf{H}$, since the quotient embeds in the component group. The last column below
gives the type of $\mathbf{H}^\circ$ over the algebraic closure. The cited tables also specify the finite forms
and the permutations of the components.
\[
\begin{array}{cll}
G&\text{KM13 table and rows}&\mathbf{H}^\circ\text{ type}\\
\hline
G_2&9:1,2&A_2\\
F_4&2:1,2&A_2^2\\
E_6^\delta&3:1,2,6,7,8,12&A_2^3\\
E_7&4:1,2&A_5A_2\\
E_8&5:1,2;\ 3,5;\ 7,8,9&A_8;\ E_6A_2;\ A_4^2
\end{array}
\]
In particular the two $G_2$ rows include both the split and unitary forms of $A_2$ \cite[Lemma~6.13]{KM13}.

First consider products of components of type $A_{2i}$. Their simply connected cover has odd
central kernel, hence odd kernel and cokernel on fixed points. A Frobenius orbit of components
contributes one group $\mathrm{SL}_{2i+1}^\delta(Q)$, over a suitable power $Q$ of $q$, with $\delta=+$ or $-$ denoting the
linear or unitary form. Its Sylow $2$-subgroup is that of $\mathrm{GL}_{2i}^\delta(Q)$ because adjoining the inverse
determinant on one line gives a subgroup of odd index $Q^{2i}(Q^{2i+1}-\delta)/(Q-\delta)$.

Carter and Fong \cite[Theorems~1 and~4]{CF} describe the Sylow $2$-subgroups of $\mathrm{GL}_{2i}^\delta(Q)$ as
products of iterated wreath products by $C_2$. The initial groups are cyclic when $Q\equiv\delta\pmod{4}$
and semidihedral when $Q\equiv-\delta\pmod{4}$. For a semidihedral group the generators can be taken
to be a rotation $r$ of order $2^t$, $t\ge3$, and an involution acting on $r$ by the power $2^{t-1}-1$. Its
derived group is $\langle r^2\rangle$ and therefore has smaller exponent than the whole group. For a nontrivial
cyclic group the same inequality is immediate. Equation~(3) and Lemma~\ref{thm:2.1} therefore give the
desired property in each product. This applies in all rows involving only components $A_{2i}$. In
these rows $Z(G)_2=1$.

In the two remaining rows $\mathbf{H}^\circ$ has type $A_5A_2$ or $E_6A_2$. Both factors are $F$-stable since they
have different ranks. In the $A_2$ factor take a torus of cycle type $(2,1)$. For its simple roots
$\alpha,\beta$ the action on their coroot span is $Qs_\alpha$, with $Q=q$ for the split form and $Q=-q$ for the
unitary form. Indeed, on the plane of triples of coordinate sum zero, the transposition of the
first two coordinates is $s_\alpha$. Unitary Frobenius adds the common sign $-1$. Enlarge this torus by
an $F$-stable maximal torus of the other factor. This gives a maximal torus of $\mathbf{G}$ since $\mathbf{H}^\circ$ has
full rank.

The $2$-element constructed in Lemma~\ref{thm:A.1}(2) belongs to the $A_2$ factor of $\mathbf{H}$ and is rational,
so lies in $H$ and hence in a conjugate of the defect group. All ambient roots have the same
length, so the lemma detects this element in its ambient centralizer. In $E_7$ the roots of the
commuting $A_5$ factor are perpendicular to $\alpha,\beta$ and already have the largest possible rank, five.
Thus the detecting character descends through the central involution by the argument following
the lemma. The centre of $E_8$ is trivial.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:D.1}]
For $p>5$ use \cite[Theorem~1.6]{Ant}. Maximal defect at
the other primes is covered by Theorem~\ref{thm:C.1}. For a nonisolated parameter, apply Lemma~\ref{thm:B.2}.
Its minimal Levi is proper. The quotient $N/L$ is a quotient of a subgroup of the component
group of the dual semisimple centralizer. That component group embeds in the geometric
centre of the simply connected cover (lift the semisimple element and take commutators). This
centre is cyclic in exceptional type except for triality. In triality an odd-order parameter has
component group of odd order inside a $2$-group, and at odd primes the small-rank calculation
above already covers all blocks. Thus the cyclicity required in the reduction holds. The factors
of the proper Levi have smaller semisimple rank. None has a quotient in $\mathcal{X}_p$ because the only
Lie types in that list are Ree or Tits, and $F_4$ is not a proper connected subdiagram of an
exceptional Dynkin diagram. The positive-defect factor in the reduction therefore has a witness
by induction, with the small fixed-point groups as treated in Section~\ref{sec:D}. This completes the
quasisimple classification.
\end{proof}

\end{document}